\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=25mm]{geometry}
\usepackage{array,float}
\usepackage[section]{placeins}
\usepackage{microtype,booktabs,graphicx,xcolor,titlesec,fancyhdr,caption}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{accent}{HTML}{1F3A68}
\hypersetup{pdftitle={The error spectrum of a record: linear, smooth, kinked and discontinuous functions of discretized data},pdfauthor={Pedro Caceres}}
\titleformat{\section}{\sffamily\bfseries\large\color{accent}}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize}{\thesubsection.}{0.5em}{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\footnotesize\color{accent}THE DISCRETIZATION OF REALITY \,$\cdot$\, PART VI \hfill PREPRINT \,$\cdot$\, 28 December 2026 (revised 30 December 2026)}\\[-6pt]
\noindent{\color{accent}\rule{\textwidth}{1.2pt}}
\vspace{4pt}

{\raggedright\sffamily\bfseries\LARGE The error spectrum of a record: linear, smooth, kinked and discontinuous functions of discretized data\par}
\vspace{9pt}
\noindent{\sffamily\bfseries Pedro Caceres}\\[2pt]
{\small Universidad Europea de Valencia, Valencia, Spain\\
\href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es} \,$\cdot$\, ORCID \href{https://orcid.org/0000-0002-6540-8993}{0000-0002-6540-8993} \,$\cdot$\, \href{https://pedrocaceres.ai}{pedrocaceres.ai}}
\vspace{8pt}

\noindent\colorbox{accent!6}{\parbox{\dimexpr\textwidth-2\fboxsep}{\small\textbf{\sffamily Abstract.}
A model is often applied to averages over cells and not to the field itself. We study how the error depends on the kind of function that is applied: linear, smooth, with a kink, or with a jump. The error spectrum $e(t)\ge0$ of a record is the error of the function $(y-t)_+$. As in the classical stop-loss calculus of actuarial risk theory, the error of every $g$ whose derivative has bounded variation is $\int e\,dg'$; where $\{F=t\}$ has measure zero and no cell average equals $t$, the error of a jump at $t$ is $-e'(t)$. For a field $F$ of class $C^2$ on the torus and cubic cells of side $a$, the mean error over the position of the mesh is $-\frac{a^2}{24}\int\nabla g(F)\cdot\Delta F+o(a^2)$ for every Lipschitz $g$ that is differentiable at $F(x)$ for almost every $x$; this covers ReLU networks under that condition. In one dimension, at a crossing with nonzero slope and to leading order, the error of a kink is of order $a^2$ and varies with the position of the mesh between $0$ and three times its mean, and the error of a jump is of order $a$, uniformly distributed with mean zero; the total error of a jump is a sum over crossings that are not independent, and it can cancel. For a field of class $C^4$ with one component, a linear reconstruction in each cell from the neighbouring averages gives the upper bounds $O(a^4)$, $O(a^3)$ and $O(a^2)$ for a function with Lipschitz second derivative, for a kink and for a jump, the last two at regular values of the field; at a level that is not regular the bound for a jump fails. For a Brownian path and $g$ of class $C^2$ with bounded and uniformly continuous $g''$, the error divided by $a$ converges in mean to $\frac1{12}\int g''(F)$, and the hypothesis on $g''$ cannot be dropped; in this integrated sense, not level by level, the spectrum is $\frac a{12}$ times the local time. The orders agree with numerical results on synthetic fields. With trained models and real data the gain of the reconstruction is much smaller: for electricity demand it lowers the error against the model on fine data by $18$ to $36\%$ in cells of one to six hours, and it does not improve the forecast of the demand. A filling learnt from a sample of fine data adds the deviations seen in similar cells. In our experiments it reduced the mean error of a smooth function and of a kink for Brownian paths by more than two orders of magnitude, which is an empirical finding and not a guarantee for a finite library; for electricity demand in cells of $12$ and $24$ hours it halved the error against the model on fine data, while the error against the measured demand fell by $2$ to $7\%$. On six public series, averaging $g$ over $30$ plausible fields gave a smaller error against the model on fine data than applying $g$ to their mean in all $72$ cases. The same fields give an error band that needs no measured output; its coverage is not guaranteed for time series and was $92\%$ on average for a nominal $90\%$, with a minimum of $74\%$.

\smallskip\textbf{\sffamily Keywords:} discretization error; cell averages; Jensen gap; convex order; ReLU networks; decision trees; subcell reconstruction; local time}}

\section{Four kinds of function}
A record of a field $F$ consists of its averages $A_c$ over cells. In most applications the record is not the end. A function $g$ is applied to it: a formula, a threshold, a trained model. The question of this part is how far $g(A_c)$ is from $g(F)$. Part~V \cite{PartV} treated the case in which the later operation is linear. Here the operation is applied point by point and may be nonlinear.

It is natural to separate three kinds of function: linear, nonlinear and differentiable, nonlinear and not differentiable. The third kind has to be divided. A kink, as in $|y|$ or in a rectified linear unit, and a jump, as in a threshold or in a decision tree, behave differently. The four cases are summarized in Table~\ref{tab:summary}, and the rest of the paper derives its entries.

\begin{table}[ht]\centering\small
\caption{Error of $g$ applied to cell averages of a smooth field in one dimension, and after a linear reconstruction in each cell. The orders after reconstruction are upper bounds, for kinks and jumps at regular values of the field (Theorem~\ref{thm:repair}).}\label{tab:summary}
\begin{tabular}{@{}llll@{}}\toprule
function & example & error & after reconstruction\\\midrule
linear & $3y+2$ & none & none\\
smooth & $e^y$ & $a^2$, the same for every mesh position to leading order & $a^4$\\
kink & $|y-t|$, ReLU & $a^2$, depends on the position & $a^3$\\
jump & $\mathbf 1(y>t)$, tree & $a$, mean zero to leading order & $a^2$\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Earlier work.} The description of all functions by one curve (Theorem~\ref{thm:spectrum}) is classical as a statement about distributions. Let $U$ be uniform on the domain, $Y=F(U)$, and $X=A_{c(U)}$ the average of the cell that contains $U$, so that $X=\mathbb E[Y\mid\text{cell of }U]$. Then
\[
e(t)=\pi_Y(t)-\pi_X(t),\qquad \pi_Z(t)=\mathbb E\,(Z-t)_+ ,
\]
the difference of the stop-loss transforms of $Y$ and $X$ \cite[\S1.4, eq.~(1.38)]{KGDD2008}. Part~2 of Theorem~\ref{thm:spectrum} is the classical representation of $\mathbb E\,g(Y)-\mathbb E\,g(X)$ through this difference, and part~4 is the variance identity that follows it, $\int(\pi_Y-\pi_X)\,dt=\frac12(\operatorname{Var}Y-\operatorname{Var}X)$ \cite[\S7.6, eq.~(7.39)]{KGDD2008}. The same representation of a convex function by the hinges $(x-u)_+$ and $(u-x)_+$ is Proposition~2.3 of Lemaire, Montes and Pag\`es \cite{LemairePages2020}. In their Proposition~2.4 they combine it with the stationarity $\mathbb E[X\mid\hat X_N]=\hat X_N$ of an optimal quantizer to prove a weak error of order $N^{-2}$ for Lipschitz convex functions. A record of cell averages is a stationary quantizer of $Y$ in exactly this sense, with the volume of the cells in place of the law, so their argument and Theorem~\ref{thm:spectrum} rest on the same identity. That averaging decreases a distribution in the convex order is standard, and weak errors of quantizers have also been studied through martingale couplings \cite{JourdainPages2020}.

In another direction, Huang \cite{Scale2026} uses the convex order in a study of scale and finds a deviation of second order in the size of the zones for Lipschitz fields, and possibly of first order for rough stationary fields. The orders $a^2$ and $a$ found here for smooth functions agree with that. Harten \cite{Harten1989} observed that cell averages contain the position of a discontinuity inside a cell and built schemes with subcell resolution on it. The reconstruction of Section~\ref{sec:repair} uses the same information for a different purpose. The fluctuation of a volume measured by a randomly placed lattice goes back to Kendall \cite{Kendall1948}.

\paragraph{Contribution.} Theorem~\ref{thm:spectrum} collects these classical identities in the form used here. What this part adds is their application to spatial records and to the mesh: the mean law over the position of the mesh for functions that are only Lipschitz, which covers ReLU networks (Theorem~\ref{thm:mean}); the dependence of the error on the position of the mesh at a crossing, and the sum over crossings, which can cancel (Theorem~\ref{thm:crossing}); the orders after a linear reconstruction inside each cell, for smooth functions, kinks and jumps (Theorem~\ref{thm:repair}); the limit for Brownian records (Proposition~\ref{prop:rough}); and the reconstruction and the filling learnt from fine data, tested on synthetic fields and on six public series. A small number of literature queries was made, which does not establish priority.

\section{The error spectrum}
Let $F$ be a bounded measurable function on a set of volume one, divided into cells $c$ of volume $V_c$ and any shape, with averages $A_c$. For a function $g$ let
\begin{equation}
E(g)=\int g(F)\,dx-\sum_cV_c\,g(A_c).
\end{equation}

\begin{theorem}[Error spectrum; classical stop-loss identities]\label{thm:spectrum}
Let $e(t)=E\bigl((y-t)_+\bigr)$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item $e\ge0$, $e$ is Lipschitz, and $e(t)=0$ for $t$ outside $[\inf F,\sup F]$.
\item If $g'$ has bounded variation, $E(g)=\displaystyle\int e(t)\,dg'(t)$.
\item If $|\{F=t\}|=0$ and no $A_c$ equals $t$, then $E\bigl(\mathbf 1(y>t)\bigr)=-e'(t)$.
\item $\displaystyle\int e(t)\,dt=\tfrac12\sum_cV_c\,\operatorname{Var}_c(F)$, half the variance of $F$ inside the cells.
\end{enumerate}
\end{theorem}
\begin{proof}
The function $(y-t)_+$ is convex, so $e\ge0$ by Jensen's inequality in each cell. For $t\ge\sup F$ both terms vanish, and for $t\le\inf F$ the function is linear on the range of $F$. If $m(t)$ and $m_A(t)$ are the volumes of $\{F>t\}$ and of the cells with $A_c>t$, then $e(t)=\int_t^\infty(m-m_A)\,ds$. This gives the Lipschitz property and part 3. For part 2, on an interval $[u,v]$ that contains the range of $F$,
\[
g(y)=g(u)+g'(u)(y-u)+\int_{(u,v]}(y-t)_+\,dg'(t).
\]
$E$ is linear and vanishes on affine functions, and Fubini's theorem gives the result. Part 4 is part 2 for $g(y)=y^2/2$.
\end{proof}

In the notation of Section~1, $e=\pi_Y-\pi_X$ is the difference of two stop-loss transforms, and parts~2 and~4 are the identities of \cite[\S7.6]{KGDD2008}; part~3 is the derivative of a stop-loss transform, $\pi_Z'(t)=-\Pr(Z>t)$, at points where both distributions are continuous. We include the short proof to keep the paper self-contained. The hinge $(y-t)_+$ is the elementary function. A linear $g$ has $dg'=0$ and no error. A smooth $g$ has $dg'=g''dt$ and averages the spectrum. A kink of strength $J$ at $t$ reads one value, $J\,e(t)$. A jump reads the slope of the spectrum. The spectrum belongs to the data and to the mesh, and the function enters only through $dg'$.

\begin{corollary}[Worst functions]
Among the functions with $\int|dg'|\le1$ the largest $|E(g)|$ is $\max e$, reached by a kink where $e$ is largest. Among those with $|g''|\le1$ it is $\frac12\sum_cV_c\operatorname{Var}_c(F)$, reached by $y^2/2$.
\end{corollary}
There is no such bound for jumps in terms of their height, except the trivial one: the slope of $e$ is limited only by the volume of the cells that cross the level $t$.

\section{The mean law}
From here on $F$ is defined on the unit torus in $D$ dimensions, the cells are cubes of side $a=1/N$, and the position of the mesh is random and uniform. $F$ may have several components, $F:\mathbb T^D\to\R^m$, as when a model has several inputs.

\begin{theorem}[Mean law]\label{thm:mean}
Let $F$ be of class $C^2$, let $g:\R^m\to\R$ be Lipschitz, and let $g$ be differentiable at $F(x)$ for almost every $x$. Then the mean of $E(g)$ over the position of the mesh is
\begin{equation}\label{eq:mean}
\overline{E(g)}=-\frac{a^2}{24}\int\nabla g(F)\cdot\Delta F\,dx+o(a^2).
\end{equation}
\end{theorem}
\begin{proof}
Let $F_a(x)$ be the average of $F$ over the cube of side $a$ centred at $x$. For a mesh with a uniform random position the mean of $\sum_ca^Dg(A_c)$ is exactly $\int g(F_a)\,dx$. By Taylor's theorem $F_a=F+\frac{a^2}{24}\Delta F+o(a^2)$ uniformly. At almost every $x$ the quotient $a^{-2}[g(F_a)-g(F)]$ tends to $\frac1{24}\nabla g(F)\cdot\Delta F$, and it is bounded because $g$ is Lipschitz. The result follows by dominated convergence.
\end{proof}
The hypothesis covers networks with rectified linear units, whose gradient exists outside a finite number of creases, provided that $F$ does not stay on a crease for a set of positive measure. No second derivative of $g$ appears.

\begin{corollary}[One component]\label{cor:scalar}
Let $m=1$ and let $t$ be a regular value of $F$. The mean spectrum is
\begin{equation}\label{eq:meanspectrum}
\overline{e(t)}=\frac{a^2}{24}\int_{\{F=t\}}|\nabla F|\,dS+o(a^2),
\end{equation}
and for $g$ of class $C^2$, $\overline{E(g)}=\frac{a^2}{24}\int g''(F)\,|\nabla F|^2dx+o(a^2)$. In one dimension a kink of strength $J$ contributes $\frac{a^2}{24}J\,|F'|$ at each crossing.
\end{corollary}
\begin{proof}
For the hinge, \eqref{eq:mean} is $-\frac{a^2}{24}\int_{\{F>t\}}\Delta F\,dx$, and the divergence theorem gives \eqref{eq:meanspectrum}. The second formula is an integration by parts.
\end{proof}
A kink and a smooth function therefore obey the same law. The curvature of the function is spread in one case and concentrated in the other.

\section{Dependence on the position of the mesh}
For a smooth $g$ the error is nearly the same for every position. For a kink and a jump it is decided in the few cells that cross the level.

\begin{theorem}[One crossing]\label{thm:crossing}
Let $D=1$, $F$ of class $C^2$, and let $F=t$ at one point with slope $s\neq0$. Let $\tau\in(-\frac12,\frac12)$ be the position of the crossing in its cell, measured from the centre in units of $a$; it is uniform for a random mesh. As $a\to0$ the error caused by the crossing satisfies:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item for a kink of strength $J$, $\;E/(J|s|a^2)\to\frac12(\frac12-|\tau|)^2$, which has mean $\frac1{24}$, maximum $\frac18$ and variance $\frac1{720}$;
\item for a jump of height $J$, $\;E/(Ja)$ tends to a uniform variable on $(-\frac12,\frac12)$, with mean $0$ and variance $\frac1{12}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Cells that do not contain the crossing give no error of these orders, because $g$ is linear, respectively constant, on their range. In the cell of the crossing $F-t=s(x-x_0)+O(a^2)$, and its average is $-s\tau a+O(a^2)$. Take $s>0$. The part of the cell with $F>t$ has length $(\frac12-\tau)a+O(a^2)$. For the hinge the integral over the cell is $\frac s2(\frac12-\tau)^2a^2$, and the record gives $s(-\tau)_+a^2$. The difference is $\frac s2(\frac12-|\tau|)^2a^2$ for both signs of $\tau$. For the jump the record gives $a$ if $\tau<0$ and $0$ if $\tau>0$, and the error is $(\frac12-\tau)a-a\,\mathbf 1(\tau<0)$, which is uniform on $(-\frac12,\frac12)$ in units of $a$. The moments are elementary integrals.
\end{proof}

At a single crossing the error of a kink lies between $0$ and three times its mean. The mean law cannot correct it completely, because the position $\tau$ matters. For a jump there is nothing to correct in the mean, and the whole error is position.

These statements are about one crossing. The total error is the sum over the crossings, and their positions in their cells are tied to one another by the field and the mesh, so the sum need not be uniform. An example pointed out by a moderator of the repository shows how far it can be from it. Let $F=\sin2\pi x$ on the circle and $t=0$. With an even number $N$ of cells the two crossings are a whole number of cells apart, $A_{c+N/2}=-A_c$, and exactly half of the averages are positive whenever none vanishes: the error of the jump is zero for almost every position of the mesh. With an odd number of cells the two positions differ by half a cell, and the two contributions add to $\pm\frac a2$. We checked both numerically.

In $D$ dimensions a level set crosses about $a^{-(D-1)}$ cells. If their contributions were independent, the fluctuation would be of order $a^{(D+3)/2}$ for a kink and $a^{(D+1)/2}$ for a jump. For a jump and a convex level set this is the order found by Kendall for the volume measured with a lattice in the plane \cite{Kendall1948}. We use it as a heuristic and test it in Section~\ref{sec:numerics}. Where a level set is flat and parallel to the mesh, the cells are not independent and the orders remain $a^2$ and $a$.

\section{Reconstruction inside the cell}\label{sec:repair}
The position $\tau$ is not lost. The average of the cell says how far the level is, and the neighbouring averages give the slope. Let $R_c$ be the affine function in the cell with average $A_c$ and with the slope given by the central differences of the neighbouring averages. Replace $g(A_c)$ by the average of $g(R_c)$ over the cell, and let $E_R(g)$ be the new error.

\begin{theorem}[Repair]\label{thm:repair}
Let $F$ be of class $C^4$ with one component.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item If $g$ is of class $C^2$ and $g''$ is Lipschitz, $E_R(g)=O(a^4)$.
\item If $g$ is linear except for a kink at a regular value of $F$, $E_R(g)=O(a^3)$.
\item If $g$ is constant except for a jump at a regular value of $F$, $E_R(g)=O(a^2)$.
\end{enumerate}
The bounds hold for every position of the mesh.
\end{theorem}
\begin{proof}
In a cell $F-R_c=P+C+O(a^4)$, where $P=O(a^2)$ is quadratic, even about the centre and of average zero, and $C=O(a^3)$ is odd. (1) $\int[g(F)-g(R_c)]=\int g'(R_c)(F-R_c)+O(a^{4})V$ with $V=a^D$. Write $g'(R_c)=g'(A_c)+g''(A_c)(R_c-A_c)+O(a^2)$. The first term integrates to zero, because $F$ and $R_c$ have the same average. The product of the second with $P$ is odd, and with $C$ it is $O(a^4)$. The third gives $O(a^2)\cdot O(a^2)$. (2) In a cell where $F$ and $R_c$ stay on one side of the kink, $g$ is linear and the two averages agree. The other cells lie within $O(a)$ of the level set, which is regular, so their number is $O(a^{-(D-1)})$. In each the error is at most the Lipschitz constant times $|F-R_c|\,V=O(a^{D+2})$. (3) $F$ and $R_c$ are on different sides of $t$ only where $|F-t|=O(a^2)$, a set of measure $O(a^2)$ at a regular value.
\end{proof}

The condition of a regular value cannot be dropped. Let $F=1-\cos2\pi x$ and $t=0$, a value that $F$ reaches with slope zero, and let a boundary between two cells lie at $x=0$. In the two cells next to it $F\approx2\pi^2x^2$, the average is $\frac23\pi^2a^2$ and the central difference gives a slope of size $2\pi^2a$, so $R_c$ is negative on one sixth of each of the two cells although $F$ is positive there. The reconstructed error of the jump is $\frac a3$ to leading order: of order $a$, not $a^2$. If $x=0$ is the centre of a cell the error vanishes. The example is due to a moderator of the repository; we checked both cases numerically.

The reconstruction also gives the spectrum from the record alone. With $h_c$ half the range of $R_c$ in one dimension and $v=A_c-t$,
\begin{equation}\label{eq:estimate}
\widehat e(t)=\sum_c a\,\Bigl[\frac{(v+h_c)^2}{4h_c}-v_+\Bigr]\mathbf 1(|v|<h_c).
\end{equation}
This curve can be computed before any model is chosen. Its value at $t$ is the error that a kink at $t$ will have, and its integral against $dg'$ is the error of $g$ (Figure~\ref{fig:spectrum}).

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{p6_fig2_spectrum.png}
\caption{(a) A field and its record with $24$ cells. (b) Error spectrum of this record, exact and estimated from the record by \eqref{eq:estimate}. The vertical axes are the same. The largest value of $e$ is $2.62\times10^{-3}$, and the estimate differs from it by at most $1.0\times10^{-4}$.}\label{fig:spectrum}
\end{figure}

\section{Rough fields}
The orders above come from the smoothness of $F$. For a Brownian path on $[0,1]$ the variance inside a cell is $a/6$ on average, and not of order $a^2$.
\begin{proposition}\label{prop:rough}
Let $F$ be a Brownian motion on $[0,1]$ and let $g$ be of class $C^2$ with bounded and uniformly continuous $g''$. Then $a^{-1}E(g)\to\frac1{12}\int_0^1g''(F)\,dx$ in mean as $a\to0$. In terms of the local time $L^t$ of $F$ on $[0,1]$ the limit is $\int g''(t)\,\frac1{12}L^t\,dt$.
\end{proposition}
\begin{proof}
In a cell, $\int[g(F)-g(A_c)]=\frac12g''(F_c)\,a\,v_c$ up to a remainder that is $o(a^2)$ in mean, where $F_c$ is the value at the left end and $v_c$ the variance of $F$ inside the cell. The $v_c$ are independent, independent of the past, with mean $a/6$ and variance of order $a^2$. The sum $\frac a2\sum_cg''(F_c)v_c$ therefore converges after division by $a$ to $\frac1{12}\int g''(F)$. The last statement is the occupation formula.
\end{proof}
The hypothesis on $g''$ cannot be dropped. For $g(y)=e^{y^2/2}$, $\mathbb E\,g(B_x)=(1-x)^{-1/2}$ is integrable on $[0,1]$, so the error has a finite mean for every $a$; but $\mathbb E\,g''(B_x)=(1-x)^{-3/2}$ is not integrable, so the proposed limit has an infinite mean and there is no convergence in mean. This example is also due to a moderator of the repository.

By Theorem~\ref{thm:spectrum} the spectrum of a Brownian record is $\frac a{12}L^t$ to leading order, in the sense of integrals against $g''$ for the functions of Proposition~\ref{prop:rough}. A smooth function and a kink have an error of order $a$. For a jump the number of cells that cross the level is of order $a^{-1/2}$, and if their errors are independent the total is of order $a^{3/4}$. The reconstruction of Section~\ref{sec:repair} does not apply, because the neighbouring averages do not determine the path inside a cell. Its mean effect can still be estimated: consecutive averages differ by a variable of variance $\frac23a$, which is four times the variance inside a cell.

\section{Numerical results}\label{sec:numerics}
The field in one dimension is $F=\sin2\pi x+0.3\cos(4\pi x+1)$, with exact averages. The functions are $3y+2$, $e^y$, $|y-t|$ and $\mathbf 1(y>t)$ with $t=0.2$. In each column the number of cells is drawn at random between the nominal $N$ and $1.5N$, so that the crossings take all positions.

\begin{table}[ht]\centering\small
\caption{Root mean square error over $2000$ meshes per entry. The order is that between the last two columns.}\label{tab:classes}
\begin{tabular}{@{}llrrrrr@{}}\toprule
 & function & $N\ge16$ & $32$ & $64$ & $256$ & order\\\midrule
averages & linear & \multicolumn{4}{c}{zero to rounding} & \\
 & smooth & $3.08\times10^{-3}$ & $7.58\times10^{-4}$ & $1.86\times10^{-4}$ & $1.16\times10^{-5}$ & $2.00$\\
 & kink & $3.47\times10^{-3}$ & $8.51\times10^{-4}$ & $2.14\times10^{-4}$ & $1.32\times10^{-5}$ & $2.01$\\
 & jump & $2.24\times10^{-2}$ & $1.11\times10^{-2}$ & $5.25\times10^{-3}$ & $1.31\times10^{-3}$ & $1.00$\\\midrule
reconstruction & smooth & $2.19\times10^{-4}$ & $1.38\times10^{-5}$ & $8.44\times10^{-7}$ & $3.27\times10^{-9}$ & $4.01$\\
 & kink & $1.58\times10^{-4}$ & $1.22\times10^{-5}$ & $1.08\times10^{-6}$ & $1.50\times10^{-8}$ & $3.08$\\
 & jump & $1.25\times10^{-3}$ & $2.51\times10^{-4}$ & $5.60\times10^{-5}$ & $3.30\times10^{-6}$ & $2.04$\\\bottomrule
\end{tabular}
\end{table}

The mean divided by the law \eqref{eq:mean} is $1.0000$ for the smooth function and $1.009\pm0.016$ for the kink at $N\ge256$. At one crossing, with $4000$ positions and $N=1024$, the kink has mean $0.0421$, maximum $0.1250$ and variance $0.00142$ (theory $0.0417$, $0.125$, $0.00139$). The jump has values between $-0.4996$ and $0.5000$ and variance $0.0841$ (theory $0.0833$).

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{p6_fig1_classes.png}
\caption{Root mean square error against the nominal number of cells (Table~\ref{tab:classes}). The linear function has no error. The orders in the legend are fitted to all points.}\label{fig:classes}
\end{figure}

\begin{table}[ht]\centering\small
\caption{Two dimensions: standard deviation of the error over $600$ meshes with $N$ to $1.5N$ cells per side. The expected order is the heuristic of Section~4.}\label{tab:plane}
\begin{tabular}{@{}llrrrll@{}}\toprule
level sets & function & $N\ge16$ & $32$ & $128$ & orders & expected\\\midrule
curved & kink & $2.05\times10^{-4}$ & $3.93\times10^{-5}$ & $1.14\times10^{-6}$ & $2.38,\,2.49,\,2.62$ & $2.5$\\
 & jump & $6.54\times10^{-3}$ & $2.12\times10^{-3}$ & $2.62\times10^{-4}$ & $1.63,\,1.45,\,1.56$ & $1.5$\\
flat, parallel to the mesh & kink & $1.29\times10^{-3}$ & $3.17\times10^{-4}$ & $1.97\times10^{-5}$ & $2.02,\,2.02,\,1.99$ & $2$\\
 & jump & $2.87\times10^{-2}$ & $1.61\times10^{-2}$ & $3.87\times10^{-3}$ & $0.84,\,0.97,\,1.08$ & $1$\\\bottomrule
\end{tabular}
\end{table}

For $1000$ Brownian paths the mean error of $y^2$ divided by its limit $a/6$ is $1.002\pm0.002$ at $N=256$. For the hinge at $t=0$ the limit is $\frac a{12}\sqrt{2/\pi}$, since the mean local time at zero is $\sqrt{2/\pi}$. The ratio rises from $0.85$ at $N=16$ to $0.98\pm0.02$ at $N=256$. The root mean square error of the jump decreases with orders between $0.69$ and $0.76$, close to the expected $\frac34$.

\subsection{A network and a tree}
Two models with two inputs were applied to the pair $(F,F_2)$ with $F_2=0.4\cos(2\pi x+0.8)+0.7\cos(4\pi x+2.1)$: a network with two hidden layers of $16$ rectified linear units, and a complete decision tree of depth $4$. Their weights and thresholds are random. Neither is trained.

\begin{table}[ht]\centering\small
\caption{Root mean square error of the average output over $60$ meshes per entry. In the reconstruction the model is evaluated at $1024$ points of each cell.}\label{tab:models}
\begin{tabular}{@{}llrrrr@{}}\toprule
model & input & $N\ge16$ & $32$ & $64$ & $128$\\\midrule
network & averages & $3.53\times10^{-3}$ & $7.62\times10^{-4}$ & $2.26\times10^{-4}$ & $4.12\times10^{-5}$\\
 & reconstruction & $2.90\times10^{-4}$ & $2.53\times10^{-5}$ & $2.48\times10^{-6}$ & $3.47\times10^{-7}$\\\midrule
tree & averages & $1.34\times10^{-1}$ & $5.14\times10^{-2}$ & $2.79\times10^{-2}$ & $1.13\times10^{-2}$\\
 & reconstruction & $1.43\times10^{-2}$ & $1.85\times10^{-3}$ & $3.26\times10^{-4}$ & $1.08\times10^{-4}$\\\bottomrule
\end{tabular}
\end{table}

The network behaves as a kinked function and the tree as a discontinuous one. The mean error of the network over $20000$ meshes, divided by \eqref{eq:mean}, is $0.89\pm0.13$, $0.92\pm0.13$, $1.03\pm0.12$ and $1.14\pm0.11$ for the four columns, compatible with $1$. The reconstruction uses no information beyond the same averages. It divides the error of the network by $12$ at $N\ge16$ and by $119$ at $N\ge128$, and that of the tree by $9$ and by $105$. The price is the evaluation of the model at several points of each cell.

\section{Trained models and real data}\label{sec:real}
The theorems assume a smooth field and exact averages. This section measures what remains of the gain when these conditions fail. The design was fixed before the results were seen, and no setting was tuned afterwards.

\subsection{Electricity demand}
The data are the half-hourly demand and temperature of Victoria, Australia, for $2012$--$2014$ \cite{VicElec}. A network with two hidden layers of $32$ rectified linear units and a decision tree were trained on $2012$--$2013$ at full resolution. Their inputs are the temperature, two harmonics of the time of day and an indicator of working days. They were then applied to $2014$ in cells of $1$ to $24$ hours, for every position of the mesh. The mean demand in $2014$ is $4610$ MW. Four procedures were compared: the model applied to the averages of all inputs; the model evaluated at every half hour with the known time and a constant temperature in the cell; the same with the linear reconstruction of the temperature; and a new model trained on averages.

\begin{table}[ht]\centering\small
\caption{Root mean square error per cell, in MW. ``Against the model'': difference from the average of the model on fine data. ``Against the demand'': difference from the measured average demand. The last column is the model with full information.}\label{tab:demand}
\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
 & & \multicolumn{3}{c}{against the model} & \multicolumn{5}{c}{against the demand}\\\cmidrule(lr){3-5}\cmidrule(l){6-10}
 & hours & averages & constant & linear & averages & constant & linear & retrained & fine\\\midrule
network & $1$ & $42$ & $6.0$ & $4.9$ & $329$ & $326$ & $326$ & $327$ & $326$\\
 & $4$ & $248$ & $25.7$ & $18.8$ & $377$ & $305$ & $305$ & $310$ & $307$\\
 & $6$ & $471$ & $39.3$ & $30.9$ & $529$ & $294$ & $292$ & $295$ & $296$\\
 & $12$ & $1067$ & $73.7$ & $73.2$ & $1068$ & $270$ & $270$ & $260$ & $268$\\
 & $24$ & $1408$ & $99.4$ & $97.7$ & $1387$ & $250$ & $250$ & $224$ & $238$\\\midrule
tree & $1$ & $94$ & $49.7$ & $37.3$ & $353$ & $343$ & $342$ & $345$ & $341$\\
 & $4$ & $221$ & $56.3$ & $37.0$ & $384$ & $318$ & $316$ & $323$ & $319$\\
 & $6$ & $296$ & $64.3$ & $46.7$ & $423$ & $305$ & $302$ & $308$ & $308$\\
 & $12$ & $572$ & $88.5$ & $85.3$ & $633$ & $280$ & $280$ & $277$ & $280$\\
 & $24$ & $524$ & $105.8$ & $103.2$ & $589$ & $261$ & $262$ & $251$ & $249$\\\bottomrule
\end{tabular}
\end{table}

Three facts can be read in Table~\ref{tab:demand} and Figure~\ref{fig:real}.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item Applying a model to averages of all its inputs can be a large mistake. At $24$ hours the network is wrong by $1408$ MW, with a mean of $-1372$ MW. The daily average of the time of day is a point that the model never saw. Evaluating the model inside the cell with the known time removes $93\%$ of this error. This step uses no reconstruction.
\item The reconstruction of the temperature has a real but moderate effect against the model: a reduction of $18$ to $28\%$ for the network and of $25$ to $36\%$ for the tree up to six hours, and of at most $4\%$ at $12$ and $24$ hours. The factors above ten of Table~\ref{tab:models} do not appear.
\item Against the measured demand the reconstruction gives nothing: the changes are at most $3$ MW. The error of the model itself, about $300$ MW, hides them. At $12$ and $24$ hours a model trained again on averages is better than either evaluation inside the cell.
\end{enumerate}

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{p6_fig3_real.png}
\caption{Electricity demand: error against the model on fine data (Table~\ref{tab:demand}) for the network and the tree.}\label{fig:real}
\end{figure}

\subsection{A photograph}
The image \texttt{china.jpg} of scikit-learn has $427\times640$ pixels. It was averaged over blocks, with eight positions of the mesh, and three functions of the colour were computed from the averages: linear light, which is smooth; the excess of brightness over one half, a kink; and membership in one of eight classes of colour, given by a tree trained on the pixels, a jump.

\begin{table}[ht]\centering\small
\caption{Photograph: root mean square error per block, and share of the variance inside the blocks that the linear function describes.}\label{tab:photo}
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
 & \multicolumn{2}{c}{smooth} & \multicolumn{2}{c}{kink} & \multicolumn{2}{c}{jump} & \\\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
block & averages & linear & averages & linear & averages & linear & share\\\midrule
$2$ & $0.0128$ & $0.0122$ & $0.0139$ & $0.0131$ & $0.167$ & $0.138$ & $0.08$\\
$4$ & $0.0182$ & $0.0174$ & $0.0181$ & $0.0171$ & $0.176$ & $0.142$ & $0.09$\\
$8$ & $0.0224$ & $0.0213$ & $0.0210$ & $0.0199$ & $0.191$ & $0.154$ & $0.08$\\
$16$ & $0.0271$ & $0.0255$ & $0.0243$ & $0.0223$ & $0.207$ & $0.164$ & $0.09$\\\bottomrule
\end{tabular}
\end{table}
The error falls by $5$ to $8\%$ for the first two functions and by $17$ to $21\%$ for the jump. It also grows slowly with the size of the block, much more slowly than $a^2$.

\subsection{The cause}
The error is caused by the variation of the field inside the cell, and a linear function can describe only part of it. For the temperature this part is between $54\%$ and $65\%$ of the variance for cells of $1$ to $6$ hours, and $7\%$ and $5\%$ for $12$ and $24$ hours, where a cell contains the daily cycle. In the photograph it is $8$ or $9\%$ at every scale, because texture and edges exist at all of them. For the smooth fields of Section~\ref{sec:numerics} the part tends to one when $a\to0$. The gain in each data set follows this number. The smoothness of the field at the scale of the cell, and not the kind of model, decides whether the reconstruction is useful. The number can be measured on any sample of fine data before the method is applied.

\section{A filling learnt from fine data}\label{sec:learnt}
Section~\ref{sec:real} leaves a question. If the neighbours do not determine the variation inside a cell, can a sample of fine data supply it?

\begin{proposition}\label{prop:best}
Let the cells be drawn at random from a population, let $X$ be what the record says about a cell (its average and those of its neighbours), and let $Y=\langle g(F)\rangle$ be the average of $g(F)$ in the cell, with $\mathbb E\,Y^2<\infty$. Among all functions of the record, $\mathbb E[Y\mid X]$ has the smallest mean square error. Its error has mean zero for every value of $X$, and its size is the mean conditional variance of $Y$, which no reconstruction from this record can reduce.
\end{proposition}
\begin{proof}
This is the characterization of the conditional mean as a projection.
\end{proof}

The conditional mean is estimated from a \emph{library} of cells for which the fine values are known. For a cell of the record, take the $K$ cells of the library whose average and differences with the two neighbours are closest. Let $R$ be the linear function of the cell and let $D_1,\dots,D_K$ be the deviations of the library cells from their own linear functions. The estimate is
\begin{equation}\label{eq:learnt}
\langle g(F)\rangle\approx\frac1K\sum_{k=1}^K\langle g(R+D_k)\rangle .
\end{equation}
Estimates of this kind converge to the conditional mean when $K\to\infty$ and $K/n\to0$, with $n$ the size of the library \cite{Stone1977}. The use of similar past cases to add detail is known in climatology as the analog method \cite{Zorita1999}. In the present setting its useful property is that the library belongs to the field: \eqref{eq:learnt} can be applied to any function $g$, smooth or not, without training again. The value $K=30$ was fixed before the first run.

\subsection{Brownian paths}
One library of $40000$ cells in units of the cell serves every size, by scaling. It has the exact law of the test paths, so this is the most favourable case.

\begin{table}[ht]\centering\small
\caption{Brownian paths: root mean square error over $400$ paths. The order is fitted to $N=16,\dots,256$. The last column is the mean error at $N=256$.}\label{tab:brownian}
\begin{tabular}{@{}llrrrr@{}}\toprule
function & filling & $N=16$ & $256$ & order & mean\\\midrule
$y^2$ & none & $1.05\times10^{-2}$ & $6.52\times10^{-4}$ & $1.00$ & $-6.5\times10^{-4}$\\
 & linear & $8.29\times10^{-3}$ & $5.16\times10^{-4}$ & $1.00$ & $-5.2\times10^{-4}$\\
 & learnt & $1.87\times10^{-3}$ & $3.33\times10^{-5}$ & $1.46$ & $4\times10^{-7}$\\\midrule
hinge & none & $4.44\times10^{-3}$ & $3.12\times10^{-4}$ & $0.96$ & $-2.4\times10^{-4}$\\
 & linear & $3.78\times10^{-3}$ & $2.52\times10^{-4}$ & $0.98$ & $-1.9\times10^{-4}$\\
 & learnt & $1.33\times10^{-3}$ & $4.92\times10^{-5}$ & $1.21$ & $2\times10^{-6}$\\\midrule
jump & none & $3.34\times10^{-2}$ & $4.62\times10^{-3}$ & $0.71$ & $3\times10^{-4}$\\
 & linear & $2.36\times10^{-2}$ & $3.21\times10^{-3}$ & $0.71$ & $1\times10^{-4}$\\
 & learnt & $1.22\times10^{-2}$ & $1.54\times10^{-3}$ & $0.74$ & $1\times10^{-4}$\\\bottomrule
\end{tabular}
\end{table}

The linear filling does not change the order, as stated in Section~6. In this experiment the learnt filling removes the mean error to the precision of the table (last column); this is a finding for a library of $40000$ cells with the exact law of the paths, not a guarantee for a finite library. What remains is a sum of nearly independent errors. For $y^2$ each of the $1/a$ cells contributes an error of order $a^2$, which gives $a^{3/2}$. For the hinge only the $a^{-1/2}$ cells near the level contribute, each with $a^{3/2}$, which gives $a^{5/4}$. The measured orders are $1.46$ and $1.21$. For the jump the error had no mean to begin with; the order stays near $\frac34$ and the error is divided by three.

\subsection{Electricity demand}
The library is made of the temperatures of $2012$--$2013$, separately for each half hour at which a cell can begin. It contains about $730$ cells for each. As a rival, a new model of the same type was trained to predict $\langle g(F)\rangle$ directly from the same information.

\begin{table}[ht]\centering\small
\caption{Demand of $2014$: root mean square error per cell, in MW. ``Direct'' is the model trained on the record for this purpose. ``Retrained'' is a model trained on the record to predict the measured demand. At most $12$ positions of the mesh.}\label{tab:learnt}
\begin{tabular}{@{}lrrrrrrrrrr@{}}\toprule
 & & \multicolumn{4}{c}{against the model} & \multicolumn{5}{c}{against the demand}\\\cmidrule(lr){3-6}\cmidrule(l){7-11}
 & hours & const. & linear & learnt & direct & const. & linear & learnt & retrained & fine\\\midrule
network & $1$ & $6.0$ & $4.9$ & $4.6$ & $27.7$ & $326$ & $326$ & $326$ & $313$ & $326$\\
 & $4$ & $25.8$ & $18.8$ & $14.6$ & $36.3$ & $305$ & $304$ & $305$ & $275$ & $306$\\
 & $6$ & $39.3$ & $30.9$ & $20.4$ & $37.7$ & $293$ & $291$ & $293$ & $261$ & $295$\\
 & $12$ & $73.7$ & $73.3$ & $35.8$ & $47.1$ & $268$ & $268$ & $262$ & $218$ & $266$\\
 & $24$ & $99.6$ & $97.9$ & $51.6$ & $64.9$ & $247$ & $247$ & $232$ & $185$ & $234$\\\midrule
tree & $1$ & $49.7$ & $37.3$ & $30.7$ & $65.1$ & $343$ & $342$ & $341$ & $349$ & $341$\\
 & $4$ & $56.3$ & $37.0$ & $28.2$ & $80.8$ & $318$ & $315$ & $316$ & $316$ & $319$\\
 & $6$ & $64.4$ & $46.7$ & $30.9$ & $80.4$ & $304$ & $300$ & $303$ & $301$ & $307$\\
 & $12$ & $88.6$ & $85.3$ & $42.8$ & $93.3$ & $278$ & $277$ & $271$ & $274$ & $278$\\
 & $24$ & $106.2$ & $103.5$ & $53.5$ & $72.3$ & $258$ & $259$ & $241$ & $232$ & $245$\\\bottomrule
\end{tabular}
\end{table}

\begin{enumerate}\setlength{\itemsep}{1pt}
\item Against the model on fine data the learnt filling is the best of the four procedures for every cell size and both models. Compared with the linear filling it lowers the error by $6$ to $34\%$ up to six hours and by about $50\%$ at $12$ and $24$ hours, where the linear filling failed.
\item It is better than the model trained for this purpose with the same information, although it was not trained for any $g$. The rival was not tuned, and a better one may exist.
\item Against the measured demand it changes nothing up to six hours. At $24$ hours it lowers the error by $6$ to $7\%$ and reaches the level of the model on fine data. A reconstruction aims at that level; the differences of $2$ and $4$ MW below it are not evidence of a better forecast.
\item If the purpose is to predict the demand, a network trained on the record is better than all of them, with $185$ MW at $24$ hours. The filling is useful when the model is given and cannot be trained again, or when many functions are applied to the same record.
\end{enumerate}
With $K=5$, $10$ and $100$ the errors at $4$, $12$ and $24$ hours change by less than $8\%$.

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{p6_fig4_learned.png}
\caption{Error against the model on fine data (Table~\ref{tab:learnt}).}\label{fig:learnt}
\end{figure}

\subsection{A library from another source}
For the photograph the library was taken from a different image, \texttt{flower.jpg}, with the $3\times3$ averages around the block as the record. The error is $0$ to $4\%$ smaller than with the linear filling for the smooth function, $5$ to $10\%$ for the kink and $4$ to $8\%$ for the jump. The mean error, which should vanish, does not: for the smooth function it is as large as before. A library describes the field from which it was taken. When the source is different, the condition of Proposition~\ref{prop:best} fails, and so does the correction of the mean.

\subsection{Comparison with other fillings}\label{sec:bench}
Copying the unknown values from similar known cases is the hot deck of survey statistics \cite{Andridge2010}. Equation \eqref{eq:learnt} is a hot deck for the deviations inside a cell. We compared it with other fillings on six public series: the electricity data; the loads of two transformers, every $15$ minutes \cite{Zhou2021}; air quality in Valencia, hourly \cite{Skforecast}; bicycle rental, hourly \cite{Fanaee2014}; and a house, every $10$ minutes \cite{Candanedo2017}. The models are a network, boosted trees and a threshold on the first input. They and all libraries come from the first $60$ to $67\%$ of each series, and the test from the rest. The cells have $3$, $6$, $12$ and $24$ hours, which gives $72$ cases. No method was tuned.

Six fillings give one field for each cell: the linear function; a cubic spline that keeps the averages; the linear function plus the mean deviation at that time of the day; the same with the deviation predicted by ridge regression or by a network; and the mean of the $30$ analogs. Two give $30$ fields and average $g$ over them: ridge regression plus residuals drawn at random from the library, and the learnt filling. The direct model is trained anew for each $g$.

\begin{table}[ht]\centering\small
\caption{Error against the model on fine data, divided by the error of the constant filling. Geometric means over $12$ cases for each series and over the $72$ cases.}\label{tab:bench}
\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
 & \multicolumn{6}{c}{one field} & \multicolumn{2}{c}{$30$ fields} & \\\cmidrule(lr){2-7}\cmidrule(lr){8-9}
 & linear & spline & profile & ridge & network & analogs & ridge & learnt & direct\\\midrule
electricity & $0.80$ & $0.72$ & $0.63$ & $0.53$ & $0.50$ & $0.53$ & $0.50$ & $0.47$ & $1.33$\\
transformer 1 & $0.85$ & $0.82$ & $0.74$ & $0.62$ & $0.62$ & $0.69$ & $0.52$ & $0.55$ & $0.88$\\
transformer 2 & $0.89$ & $0.82$ & $0.76$ & $0.77$ & $0.81$ & $0.77$ & $0.56$ & $0.58$ & $1.78$\\
air, Valencia & $0.97$ & $1.00$ & $1.02$ & $0.85$ & $0.85$ & $0.87$ & $0.91$ & $0.74$ & $0.74$\\
bicycles & $0.87$ & $0.81$ & $0.69$ & $0.63$ & $0.62$ & $0.64$ & $0.56$ & $0.56$ & $0.84$\\
house & $0.77$ & $0.69$ & $0.62$ & $0.56$ & $0.58$ & $0.59$ & $0.51$ & $0.53$ & $1.98$\\\midrule
all & $0.85$ & $0.81$ & $0.73$ & $0.65$ & $0.65$ & $0.67$ & $0.58$ & $0.56$ & $1.17$\\\bottomrule
\end{tabular}
\end{table}

\begin{enumerate}\setlength{\itemsep}{1pt}
\item Several fields are better than their mean. The learnt filling is better than the mean of its own $30$ analogs in all $72$ cases, with an error $16\%$ smaller. For ridge regression the gain is $11\%$, with a loss in the air of Valencia. This is the content of Section~2: the mean field has too little variation, and a function that is not linear sees the difference.
\item We had predicted that the learnt filling would be the best in more than half of the cases. It is the best in $33$ of $72$. Ridge regression with residuals is the best in $32$, and the learnt filling is better than it in $39$. The clear difference is in the air of Valencia, probably because residuals drawn without regard to the state of the cell describe it poorly.
\item The direct model is the worst in the mean, and the best one for the threshold in the air of Valencia and in the bicycles. It has to approximate $g$ again, while a filling evaluates the given $g$. We did not separate this cause from the change of the series between the two periods.
\end{enumerate}
The comparison measures the agreement with the model on fine data. It says nothing about the quality of that model: for the transformers and the house the models predict the later part of the series worse than its mean does.

\subsection{An error band without measured outputs}\label{sec:band}
The $K$ values $y_k=\langle g(R+D_k)\rangle$ of \eqref{eq:learnt} also describe what the record leaves open. Let $q_{0.05}$ and $q_{0.95}$ be their quantiles. The band $[q_{0.05},q_{0.95}]$ is too narrow, because the analogs are not exact draws and $K$ is small. It can be corrected with the fine sample alone. On cells of the library the mean of $g$ is known, since $g$ can be evaluated on the fine data. Fill each of them with analogs that are not close to it in time, and let $c$ be the $0.9$ quantile of
\begin{equation*}
\max\bigl(q_{0.05}-\langle g(F)\rangle,\ \langle g(F)\rangle-q_{0.95}\bigr)
\end{equation*}
over $400$ of them. The band is $[q_{0.05}-c,\,q_{0.95}+c]$. This is the conformal correction of quantile bands \cite{Romano2019}. It uses no measured output, because the quantity to be covered is the answer of the given model on fine data. The guarantee of the method requires that library and new cells be exchangeable. Time series are not, so the share has to be tested.

In the $72$ cases of Section~\ref{sec:bench}, with one seed of each model and the last part of each series as test, the share of cells inside the band of $90\%$ was $92\%$ in the mean, and $84\%$ before the correction. For the network and the trees alone it was $91\%$ and $80\%$. In five of the $72$ cases it was below $85\%$, with a minimum of $74\%$ for the threshold in the first transformer and cells of $12$ hours. Figure~\ref{fig:band} shows an example.

\begin{figure}[ht]\centering
\includegraphics[width=.97\textwidth]{cell_filler_demo.png}
\caption{Electricity demand, network, cells of $12$ hours: difference with the model on fine data, in the five weeks of $2014$ with the largest error of the uncorrected prediction. The band should contain zero in $90\%$ of the cells; over the whole year it does in $91\%$.}\label{fig:band}
\end{figure}

\section{Reading of the result}
The same record can be adequate for one model and inadequate for another. The spectrum separates the two sides. It says where, among the values of the field, the record is weak. A kink placed at a maximum of $e$ suffers the largest error, and a threshold placed where $e$ is steep suffers the largest error of its kind.

The relation to the other parts of the series is the following. Part~V \cite{PartV} is the linear case with an operator that acts between cells. The present part is the pointwise nonlinear case without feedback. When the output of a discontinuous function is fed back into its input, the errors do not only add: they create states that the continuous model does not have. That case is the subject of \cite{Sensitivity}. The cause is the same in both, the jump, and there too a continuous reconstruction removes it.

\section{Status and open points}
The theorems and Propositions~\ref{prop:rough} and~\ref{prop:best} have the proofs given here, which have not been checked by a second person. The orders in $D\ge2$ for the fluctuation, and the order $\frac34$ for a jump of a Brownian path, are heuristic and supported by the numerical results.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item \emph{Several inputs.} The spectrum is defined for one component. For several components Theorem~\ref{thm:mean} gives the mean, but there is no single curve that contains all functions.
\item \emph{Noise.} The averages are exact. With noise of size $\sigma$ the position of a crossing is uncertain by $\sigma/|\nabla F|$, and the reconstruction is useful only if this is smaller than $a$.
\item \emph{Fields with jumps.} If $F$ itself is discontinuous, the central differences fail near the discontinuity. Methods as in \cite{Harten1989} are needed.
\item \emph{Real data.} Section~\ref{sec:real} covers one region, one test year and one photograph, with models that were not tuned. The comparison of Section~\ref{sec:bench} is restricted to series with a daily cycle. How fast a library degrades when the field changes with time is not known.
\item \emph{Networks with compressed activations.} Activations stored with $2$ to $4$ bits, each level being the mean of its cell, are a record in the sense of Section~2, unit by unit. The spectrum of one layer does not include the kinks of the later layers. We added a term for them to the usual estimate, mean square error times mean curvature of the loss \cite{Dong2020}, and tested it on ten networks with six hidden layers, five for handwritten digits and five for electricity demand. It gave no improvement: the rank correlation with the measured change of the loss was $0.84$ against $0.85$ for the digits and $0.96$ for both in the demand. The estimates did not choose a better distribution of bits among the layers than equal bits. How the error accumulates through layers is open.
\end{enumerate}

\section*{Code availability}
The code is available on request from the author at \href{mailto:pedrocaceres@pedrocaceres.ai}{pedrocaceres@pedrocaceres.ai}.

\section*{Use of AI tools}
The derivations, computations, code and drafting were carried out with the assistance of Claude (Anthropic; model Opus 5.6). The author directed the work and is responsible for the content.

\FloatBarrier

\end{document}